\documentclass[11pt,reqno]{amsart}
\usepackage[a4paper,textwidth=148mm,textheight=224mm,centering]{geometry}
\usepackage{amssymb,booktabs}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Uniqueness of four-term sums along restricted Collatz valleys},pdfauthor={MoZiling8},pdflang={en}}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\Z}{\mathbb Z}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\floor}[1]{\lfloor #1\rfloor}
\title[Four-term sums along restricted Collatz valleys]{Uniqueness of four-term sums\\along restricted Collatz valleys}
\author{\NoCaseChange{MoZiling8}}
\keywords{Collatz map, Syracuse map, generalized Sidon set, additive relation, computer-assisted proof}
\subjclass[2020]{Primary 11B13, Secondary 11B83}
\date{26 December 2026 (UTC), preprint version 1.0.0}
\begin{document}
\begin{abstract}
Consider a positive integer trajectory in which each step takes $u$ to
$9u/8$ or $(27u-1)/16$ and the result is integral. We prove that the
entries of any one trajectory, together with zero, form a $B_4$ set.
Thus a sum of at most four positive entries determines the multiset
of its summands, including its size. The step $3\mapsto5$ shows that
the order is sharp after zero is adjoined. The proof is computer-assisted.
Working backwards from the last term of a putative relation, we bound
the accumulated affine error by $1/11$. A congruence modulo $9$ then
bounds each successive gap in the support. An exhaustive integer
calculation leaves five cases, all excluded by a sharper error estimate.
We deduce the same uniqueness property for selected valleys of the odd
Collatz map with successive valuation patterns $(1,2)$ and $(1,1,2)$.
\end{abstract}
\maketitle
\section{The problem and the result}

A sum of entries of a strictly increasing sequence need not reveal
how many entries were used. We study this question for two affine
maps whose domains impose different congruences. Starting at a
positive integer $u_0$, allow the steps
\begin{equation}\label{eq:maps}
 A(u)=\frac{9u}{8}\quad (u\equiv0\pmod8),\qquad
 B(u)=\frac{27u-1}{16}\quad (u\equiv3\pmod{16}).
\end{equation}
These are precisely the integrality conditions. The domains are
disjoint, and both maps increase every admissible input. A trajectory
may stop at any point. Arbitrarily long finite trajectories exist,
since $8^n$ permits $n$ consecutive steps of type $A$.

Recall that a set $S$ of integers is a $B_h$ set if each integer has
at most one representation as a sum of exactly $h$ elements of $S$,
up to permutation and with repetitions allowed
\cite[Section~1]{Nathanson}.

\begin{theorem}\label{th:main}
For every trajectory of \eqref{eq:maps}, finite or infinite,
$S=\{0\}\cup\{u_i\}$ is a $B_4$ set.
\end{theorem}

Equivalently, if two sums of one to four positive entries from the
same trajectory agree, their multisets of indices agree. Indeed,
one may pad each side with zeros, and strict increase distinguishes
the indices. Thus for $n$ positive entries the fourfold sumset has
size $\abs{4S}=\binom{n+4}{4}$. In particular no three distinct
entries form an arithmetic progression.

The order is sharp for this choice of $S$. The step $B(3)=5$ gives
\[
 3+3+3+3+3=5+5+5+0+0.
\]
This example requires zero. It leaves open the corresponding question
for five positive summands on each side.

\subsection{Valleys of the odd Collatz map}
For a positive odd integer $w$ put
\[
 \nu(w)=v_2(3w+1),\qquad U(w)=(3w+1)/2^{\nu(w)}.
\]
Here $v_2$ is the exponent of $2$ in a positive integer. Consider
successive blocks of $U$-steps whose lists of valuations are $(1,2)$
or $(1,1,2)$. Require every block boundary to be $3$ modulo $4$.
We call these boundary values \emph{valleys}. Each block consists of
one or two rises followed by a fall.

\begin{corollary}\label{cor:valleys}
The valleys from the end of the first block onwards, together with
zero, form a $B_4$ set. The initial valley may also be included if it
is $31$ modulo $36$.
\end{corollary}
\begin{proof}
The two block maps are
\[
 w\longmapsto(9w+5)/8,\qquad w\longmapsto(27w+19)/16.
\]
Both outputs are $4$ modulo $9$. Combining this with the boundary
condition gives $w\equiv31\pmod{36}$. Substituting $w=36u-5$ at
both ends of a block gives \eqref{eq:maps}.

If equal sums have $p$ and $q$ positive valley terms, then
$31(p-q)\equiv0\pmod{36}$. Since $0\le p,q\le4$, this forces
$p=q$. The translations by $-5$ cancel, and division by $36$
reduces the equality to Theorem~\ref{th:main}.
\end{proof}

Conversely, each legal step of \eqref{eq:maps} realizes its stated
valuation block. At the input $w=36u-5$ one has $v_2(w+1)=2$
for $A$ and $3$ for $B$. Whenever this valuation is at least two,
$\nu(w)=1$ and $U(w)+1=3(w+1)/2$. After one or two such steps,
division of the next $3w+1$ by four yields the odd boundary value
$36u'-5$ given by the block formula. The final valuation is therefore
exactly two. The example proving sharpness for $S$ does not transfer
under this translation, since the two sides use different numbers of
positive terms.

\subsection{Comparison with an earlier criterion}
An AI agent manuscript \cite[Theorem~2]{Mahler} gives sufficient
conditions for uniqueness of four-term sums from the entire sequence
of odd states in a segment. For $L$ odd steps and total valuation $J$,
one such condition requires a starting value above
$4\cdot2^J((3/2)^L-1)$. Another requires an endpoint at least $4\cdot6^L$.
Corollary~\ref{cor:valleys} imposes no extra height condition, but
only applies to the specified subsequence.

For example, the word $BBA$ gives
\[
\begin{array}{c|rrrr}
 u &163&275&464&522\\
 36u-5 &5863&9895&16699&18787
\end{array}
\]
with $L=8$ and $J=11$. The two thresholds are $201\,760$ and
$6\,718\,464$, respectively. Neither condition holds for the whole
segment. The corollary still applies to all four displayed valleys.
We use neither criterion in the proof. Convergence of general
Collatz orbits remains open.

\section{A finite reduction for signed relations}\label{sec:reduction}

Suppose two distinct representations give a collision. Cancel common
terms, discard zeros and collect equal indices. After exchanging the
two sides if necessary, we have
\begin{equation}\label{eq:rel}
 \sum_{j=0}^{d}e_j u_{i_j}=0,\quad
 i_0<\cdots<i_d,\quad e_j\in\Z\setminus\{0\},\quad e_d>0.
\end{equation}
Write $e^+=\max(e,0)$ and $e^-=\max(-e,0)$. Each of
$\sum e_j^+$ and $\sum e_j^-$ is at most four. In particular $d\le7$.
For the reduction let $h$ be a positive integer bounding both sums
and assume $9\nmid e_j$ for every $j$. This holds
automatically when $h=4$. Any single collision has finite support,
even on an infinite trajectory.

\subsection{An approximation anchored at the last entry}
Set $v_{i_d}=u_{i_d}$ and compute $v_i$ backwards using $8v_{i+1}/9$
for an $A$-step and $16v_{i+1}/27$ for a $B$-step. This drops the
additive term in the second inverse map.

\begin{lemma}\label{lem:error}
For $s=i_d-i$ and $\theta_i=u_i-v_i$ we have
\begin{equation}\label{eq:delta}
 0\le\theta_i\le\delta_s:=\frac{1-(16/27)^s}{11}<\frac1{11}.
\end{equation}
Consequently, with $s_0=i_d-i_0$,
\begin{equation}\label{eq:epsilon}
 \left|\sum_{j=0}^d e_j v_{i_j}\right|\le h\delta_{s_0}.
\end{equation}
\end{lemma}
\begin{proof}
The two backward error updates are $8\theta/9$ and $(16\theta+1)/27$.
On $[0,1/11]$ the second exceeds the first by $(1-8\theta)/27$.
Iterating the second update from zero gives $\delta_s$, proving
\eqref{eq:delta} by induction. The two sums of errors with positive
and negative coefficients, taken separately with absolute weights,
both lie in $[0,h\delta_{s_0}]$. Now subtract and use \eqref{eq:rel}.
\end{proof}

\subsection{Reading the support from right to left}
A gap of $g\ge1$ steps with $k$ occurrences of $B$ has multiplier
\begin{equation}\label{eq:ratio}
 R(g,k)=(9/8)^g(3/2)^k=\frac{3^{2g+k}}{2^{3g+k}},
 \qquad 0\le k\le g.
\end{equation}
This is the ratio of the later $v$ to the earlier $v$, regardless of
the order of the steps. At support index $i_j$ define the rational number
\[
 C_j=\frac{1}{v_{i_j}}\sum_{\ell=j}^d e_\ell v_{i_\ell}.
\]
Then $C_d=e_d$ and, for the gap from $i_j$ to $i_{j+1}$,
\begin{equation}\label{eq:read}
 C_j=e_j+R(g,k)C_{j+1}.
\end{equation}
Put $s=i_d-i_j$. The denominator of $C_j$ divides $2^{4s}$.
Reduction modulo $9$ is defined because the denominator is invertible
modulo $9$. Each $R(g,k)$ vanishes modulo $9$, so
\begin{equation}\label{eq:nonzero}
 C_j\equiv e_j\not\equiv0\pmod9,\qquad |C_j|\ge 2^{-4s}.
\end{equation}

Let $a(s)$ be the least positive input admitting at least $s$ steps.
It is nondecreasing. For the computation use the lower bound
$\alpha_s=a(\min(s,16))$ and put $D_s=11\alpha_s-1$. If the suffix
starting at $i_j$ has used all but $p$ positive and $n$ negative
units of the two budgets, a necessary condition is
\begin{equation}\label{eq:budgets}
 -\frac{8p}{9}-\frac{h}{D_s}
 \ \le C_j\le\
 \frac{8n}{9}+\frac{h}{D_s}.
\end{equation}
Indeed $v_{i_j}\ge D_s/11$, and each earlier $v$ is at most
$8v_{i_j}/9$. Divide \eqref{eq:epsilon} by $v_{i_j}$ and bound the
contributions of the two signs separately.

\begin{proposition}\label{prop:finite}
For fixed $h$, existence of a relation \eqref{eq:rel} with both
budgets at most $h$ and $9\nmid e_j$ for every $j$ can be decided
by a finite computation.
\end{proposition}
\begin{proof}
Since $D_s\ge10$, \eqref{eq:budgets} implies
$|C_j|\le (8/9+1/10)h<h$. To prepend a coefficient $e$ across
a gap of length $g$ we need $|e+R(g,k)C_j|<h$. Thus
\begin{equation}\label{eq:gap}
 (9/8)^g |C_j|\le R(g,k)|C_j|<2h,\qquad
 (9/8)^g<2h\,2^{4s}.
\end{equation}
This bounds the next gap at every node. There are at most $2h-1$
extensions. Once the entire support is fixed,
$2^{-4s_0}v_{i_0}\le |C_0|v_{i_0}\le h\delta_{s_0}$, so
$u_{i_0}<(1+h\,2^{4s_0})/11$. One can now test each possible
starting integer along the finite segment.
\end{proof}

For $h=4$ we avoid enumerating those starting integers. We retain
only the gap lengths and their counts of $B$. This relaxation can
include combinations that no integer trajectory realizes.

\section{The exhaustive calculation}\label{sec:search}

From now on $h=4$. The calculation below is part of the proof of
Theorem~\ref{th:main}. Its input consists only of the maps, budgets
and explicit table parameters. Comparisons use exact arithmetic.

\subsection{The minimum input table}
For a given finite word in $A,B$, write all pairs of nonnegative
initial and final values as
\[
 (x+tM,y+tN),\qquad t=0,1,2,\ldots,\qquad 0\le x<M.
\]
Allowing zero simplifies the parameterization. Start the empty word
with $(x,y,M,N)=(0,0,1,1)$. To append the step $(nu-c)/m$ on
$u\equiv r\pmod m$, take
\[
 (m,r,n,c)\in\{(8,0,9,0),(16,3,27,1)\}.
\]
Since $N$ is odd, let $t_0$ be the least nonnegative residue of
$(r-y)N^{-1}$ modulo $m$. The new tuple is
\[
 \left(x+t_0M,\frac{n(y+t_0N)-c}{m},mM,nN\right).
\]
Indeed the surviving parameters are precisely $t=t_0+mt'$ with
$t'\ge0$. For each word the least positive start is $x$ if $x>0$
and $M$ otherwise. Taking the minimum over all words of each length
up to $16$ gives, in particular,
\[
\begin{gathered}
 a(0)=1,\quad a(1)=3,\quad a(2)=19,\quad a(3)=163,\\
 a(12)=1\,043\,169\,280,\qquad a(16)=1\,430\,425\,120\,768.
\end{gathered}
\]
For longer words, replacing $a(s)$ by $a(16)$ only enlarges the
admissible interval in \eqref{eq:budgets}.

\subsection{Extensions and the gap table}
A state $(p,n,C,s)$ records the remaining budgets, the current
suffix value and its span. If $C<0$, reverse all signs and interchange
$p,n$, so that $C>0$. The budgets are upper bounds. An extension
chooses any nonzero integer $-n\le e\le p$, leaving
$p'=p-e^+$ and $n'=n-e^-$. At the new state the suffix value is
$C'=e+RC$ and the span is $s+g$. Since $D_{s+1}\le D_{s+g}$,
\eqref{eq:budgets} requires
\begin{equation}\label{eq:interval}
 \frac{-8p'/9-4/D_{s+1}-e}{C}
 \le R\le
 \frac{8n'/9+4/D_{s+1}-e}{C}.
\end{equation}
We retest \eqref{eq:budgets} with the actual $D_{s+g}$ before recursion.

The table holds all $20\,300$ pairs $(g,k)$ with $1\le g\le200$
and $0\le k\le g$. We sort on the integer $2^{800}R(g,k)$ and take
the closed interval in \eqref{eq:interval} by binary search, rounding
the scaled left endpoint up and the right endpoint down. At \emph{each}
state with unused capacity, the program requires
\begin{equation}\label{eq:guard}
 (9/8)^{201}C>8.
\end{equation}
A failed check aborts the computation. Once the check passes,
\eqref{eq:gap} excludes all gaps beyond the table. Thus the length
$200$ is a checked implementation choice.

\subsection{A filter for the last two units}
At a state of span $s\ge12$ put $K=2^{27}$. Since $4K<D_{12}$,
the error in \eqref{eq:epsilon} divided by the current $v$ is less
than $1/K$. A unit at any earlier position has relative magnitude
$1/R(g,k)$, where $g$ is now its distance from the \emph{current}
position. Form the set of integers
\[
 V=\{0\}\cup\{\floor{K/R(g,k)}:1\le g\le200,\ 0\le k\le g\}.
\]
The inequality $(9/8)^{201}>K$ puts every greater distance in
bin zero. Zero also represents an unused unit.

Write $t=\floor{K|C|}$. If $p+n=1$, retain the state only if
$|t-v|\le2$ for some $v\in V$. If $p+n=2$, retain it only if $t$
is within $3$ of $v+w$ or $|v-w|$ for some $v,w\in V$.
To justify these tests, multiply the normalized relation by $K$.
The resulting error is strictly less than one. Each earlier unit
loses less than one under flooring. Taking the absolute value cannot
increase a difference, and flooring the final magnitude costs less
than one more. With $r$ units the integer discrepancy is therefore
strictly less than $r+2$. The filter permits coincident positions,
absent terms and independently chosen bins, so it cannot eliminate
a genuine relation.

\subsection{Exhaustion and stopping rule}
Start at $(4-e,4,e,0)$ for $e=1,2,3,4$. The following procedure
specifies the recursion. In the code the positive and negative
budgets are \texttt{p,n}, and the exact value of $C$ is stored as
$X/2^d$ with a nonnegative integer exponent $d$.
\begin{enumerate}
\item Normalize the sign. If $C D_s\le4$, record the node as a
possible stop. Continue even after recording it if $p+n>0$.
\item If $p+n=0$, return. Otherwise check \eqref{eq:guard}. For
each allowed $e$ take all rows in \eqref{eq:interval}.
\item For each row form $(p',n',C',s+g)$. Apply the filter when
eligible and test \eqref{eq:budgets}. Recurse on each surviving state.
\end{enumerate}

A true relation starts at one of the four roots. At each stage it
prescribes an allowed signed coefficient, a gap and the number of
$B$-steps in that gap. Reversing signs gives a bijection on possible
completions. The preceding bounds retain the prescribed extension.
When the whole support has been read, \eqref{eq:epsilon} and
$v_{i_0}\ge D_{s_0}/11$ require $|C_0|D_{s_0}\le4$. The relation
must therefore occur among the recorded stops. This argument also
covers unequal numbers of positive summands.

For example, begin with the last coefficient $1$ and prepend $-1$
across one $A$-step. The new value is $-1+9/8=1/8$. Since
$D_1=32$, the stopping test holds with equality. This is why a
strict cutoff at this stage would change the list of candidates.
Both signs still have unused capacity.

\newpage
\section{The five remaining cases}\label{sec:finish}

\begin{proof}[Proof of Theorem~\ref{th:main}, continued]
The filter has $1\,677$ bins. The search examines a total of
$50\,369\,439$ rows across all intervals, counting repeated visits.
The largest span visited is $157$ and the largest accepted gap
is $110$. There are five possible stops.
For a complete support of span $s$ we can improve the stopping
test by retaining the exact bound from \eqref{eq:delta}. Since
$v_{i_0}\ge a(s)-\delta_s$, \eqref{eq:epsilon} gives
\begin{equation}\label{eq:end}
 |C_0|\le\frac{4\delta_s}{a(s)-\delta_s}.
\end{equation}
The table groups all five stops by span.
\[
\begin{array}{cccc}
\toprule
 s & \text{Number of stops} & |C_0| & 4\delta_s/(a(s)-\delta_s)\\
\midrule
 1 & 1 & 1/8   & 1/20\\
 2 & 1 & 1/64  & 43/3452\\
 3 & 3 & 1/512 & 1417/801728\\
\bottomrule
\end{array}
\]
In every row the third entry exceeds the fourth. This contradicts
\eqref{eq:end} for every possible stop.
\end{proof}

\subsection{Reproducing the proof}
From the root of the \href{https://github.com/MoZiling8/collatz-four-sums/releases/tag/v1.0.0}{versioned package},
run the following with Python 3.10 or later.
\begin{center}
\texttt{python -I -B -S -X utf8 checks/verify.py}
\end{center}
The five paths in \texttt{checks/results.txt} use the coefficient
signs chosen after normalizing the preceding suffix. The label
\texttt{abs(B)} in that log denotes $|C_0|$. The program also
enumerates all fourfold sums on the trajectories starting at
$1,\ldots,65\,536$ as a separate control. The proof relies on the
search over signed supports in Section~\ref{sec:search}.

The supplementary program \texttt{checks/audit.py} recomputes the
input minima by composing each word before solving its congruence.
It also compares pairs of distinct index multisets on words of length
one to three by solving linear equations in the initial integer,
and checks the gap table and the filter neighborhoods.
Both programs use only the Python standard library.
\begin{center}
\url{https://github.com/MoZiling8/collatz-four-sums}
\end{center}

\subsection{Human and AI contributions}
The human researcher chose the line of inquiry, posed successive
questions about Collatz recurrences and requested proof checks and
a literature search. OpenAI Codex carried out most of the mathematical
work, including the precise formulation, the reduction to finite
search and the development of the verification programs. It ran the
computations, searched for related work and drafted the Chinese
and English texts. The human researcher has not independently checked
the entire proof. The manuscript has not undergone independent peer
review.
\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
% \MRhref is called by the amsart/book/proc definition of \MR.
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}

\end{document}